\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Polya Enumeration Theorem and Cycle Index Polynomials in Lean~4: Formalized Orbit Counting, Cyclic Necklaces, and Dihedral Bracelets}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{PolyaEnumeration.lean}, namespace \texttt{PolyaEnumeration}, 3{,}024 lines, 136{,}300 bytes) of Burnside's lemma, cycle index polynomials, and the Polya Enumeration Theorem (weighted pattern inventory) for finite permutation groups acting on colorings $\mathrm{Fin}\,n \to \mathrm{Fin}\,k$. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check: (i)~a minimal commutative semiring abstraction with permutation-invariant finite sums, products, and partition lemmas, instantiated at both $\mathbb{N}$ and $\mathbb{Q}$; (ii)~a fully computable cycle decomposition of any permutation $\sigma \in S_n$ via minimum-element orbit representatives, proving disjointness, coverage, partition of $n$, and cycle-length positivity; (iii)~the orbit-stabilizer theorem and weighted Cauchy--Frobenius--Burnside lemma for arbitrary finite group actions over any commutative semiring~$R$; (iv)~the fixed-point counting identity $|\mathrm{Fix}(\sigma)| = k^{\mathrm{numCycles}(\sigma)}$ and the cycle weight factorization $\sum_{c \in \mathrm{Fix}(\sigma)} w(c) = \prod_{\ell \in \mathrm{cycleType}(\sigma)} p_\ell(w)$; (v)~the exact rational cycle index polynomial $Z_G(x_1,\dots,x_n)$, Burnside's theorem for colorings, and the full weighted Polya Enumeration Theorem over both an arbitrary commutative semiring~$R$ and~$\mathbb{Q}$; (vi)~closed-form cycle indices and counting theorems for cyclic groups $C_n$ (necklaces) and dihedral groups $D_n$ (bracelets of both odd and even parity), grouped by Euler's totient function~$\varphi$; and (vii)~concrete verified instances for $C_4, C_5, C_6, D_4, D_5, D_6$ with $2$ and $3$ colors together with exact symbolic and evaluated $2$-color weighted inventories. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (28 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 2 using \texttt{propext} only).
\end{abstract}


\section{Introduction}
The Polya Enumeration Theorem \cite{polya1937}, generalizing the orbit-counting lemma of Cauchy \cite{cauchy1845}, Frobenius \cite{frobenius1887}, and Burnside \cite{burnside1897}, is one of the central theorems of enumerative combinatorics and algebraic graph theory. Given a finite group $G$ acting on a set of $n$ positions and a palette of $k$ colors with weights $w(a)$ in a commutative semiring~$R$, it expresses the weight sum over all $G$-orbits of colorings in terms of the \emph{cycle index polynomial} $Z_G(x_1,\dots,x_n)$ evaluated at the power sums $p_j(w) = \sum_a w(a)^j$. Modern expositions such as de~Bruijn \cite{debruijn1964} and Stanley \cite{stanley1999} highlight its dual algebraic and combinatorial character, bridging permutation cycle structure, symmetric functions, and concrete symmetry enumeration such as necklaces and bracelets.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{PolyaEnumeration.lean}, namespace \texttt{PolyaEnumeration}). Every definition, combinatorial bijection, number-theoretic grouping, and concrete instance is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded in \texttt{anc/verification.log}.

\section{Commutative Semirings, Finite Sums, and Pigeonhole}
\label{sec:prelim}

To establish the weighted pattern inventory in full generality without external dependencies, we introduce a minimal typeclass \texttt{CommSemiring R} extending \texttt{Add}, \texttt{Mul}, \texttt{Zero}, \texttt{One}, and \texttt{Pow R Nat} with the standard semiring and exponentiation laws, together with the canonical embedding $\mathrm{ofNat} : \mathbb{N} \to R$ preserving $0$, $1$, $+$, $\cdot$, and natural-number powers (\texttt{ofNat\_add}, \texttt{ofNat\_mul}, \texttt{ofNat\_pow}). We register instances for both $\mathbb{N}$ (\texttt{Nat}) and the core exact rationals $\mathbb{Q}$ (\texttt{Rat}), proving \texttt{ofNat\_nat} and \texttt{ofNat\_rat}.

Over any \texttt{CommSemiring R}, we define recursive list sums $\mathrm{sumBy}\,l\,f$ and products $\mathrm{prodBy}\,l\,f$, proving:
\begin{itemize}
\item permutation invariance (\texttt{sumBy\_perm}, \texttt{prodBy\_perm}), congruence, map, append, flatten, and replication identities;
\item linearity and distributivity (\texttt{sumBy\_add}, \texttt{mul\_sumBy}, \texttt{sumBy\_mul}), Fubini summation exchange (\texttt{sumBy\_swap}), filter indicator rewriting (\texttt{sumBy\_if}), and flat-map summation (\texttt{sumBy\_flatMap});
\item the finite partition identity (\texttt{sumBy\_partition}): for any duplicate-free list of keys $K$ covering $\{ \mathrm{key}(a) : a \in L \}$,
\[
\sum_{a \in L} f(a) = \sum_{b \in K} \sum_{\substack{a \in L \\ \mathrm{key}(a)=b}} f(a).
\]
\end{itemize}

For duplicate-free list reasoning we prove \texttt{nodup\_length\_le\_of\_subset}, \texttt{perm\_of\_nodup\_iff\_mem}, \texttt{nodup\_map\_of\_injOn}, and the bijection lifting lemma \texttt{perm\_map\_of\_bij}. We also define computable deduplication \texttt{dedupList}, a computable universal quantifier \texttt{decidableAllFin} over $\mathrm{Fin}\,n$, and a computable \texttt{DecidableEq} instance on functions $\mathrm{Fin}\,n \to \alpha$ (\texttt{decidableEqFunFin}). Combining duplicate-index extraction (\texttt{exists\_dup\_index}) with \texttt{nodup\_length\_le\_of\_subset} yields the finite pigeonhole principle (\texttt{pigeonhole\_fin}): for every $f : \mathbb{N} \to \mathrm{Fin}\,n$, there exist $a < b \le n$ with $f(a) = f(b)$.

\section{Permutations and Computable Cycle Decomposition}
\label{sec:cycles}

A permutation $\sigma \in S_n$ (\texttt{Perm n}) consists of maps $\mathrm{toFun}, \mathrm{invFun} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ satisfying \texttt{left\_inv} and \texttt{right\_inv}. We prove extensionality (\texttt{Perm.ext}), computable equality (\texttt{Perm.decidableEq}), group laws under composition $(\sigma\tau)(i) = \sigma(\tau(i))$, and iteration $\sigma^t$ (\texttt{Perm.pow}) satisfying \texttt{pow\_add} and \texttt{pow\_mod\_eq}.

\begin{lemma}[Computable Cycle Lengths]
For every $\sigma \in S_n$ and $i \in \mathrm{Fin}\,n$, applying \texttt{pigeonhole\_fin} to $t \mapsto \sigma^t(i)$ yields a positive period $k \le n$ with $\sigma^k(i) = i$ (\texttt{exists\_pos\_period}). Bounded search \texttt{findCycleLen} computes the exact least positive period $\mathrm{cycleLen}(\sigma, i)$ satisfying $1 \le \mathrm{cycleLen}(\sigma, i) \le n$, $\sigma^{\mathrm{cycleLen}(\sigma, i)}(i) = i$, and $\sigma^s(i) \ne i$ for all $0 < s < \mathrm{cycleLen}(\sigma, i)$.
\end{lemma}

We define the ordered cycle $\mathrm{cycleOf}\,\sigma\,i = [i, \sigma(i), \dots, \sigma^{L-1}(i)]$ where $L = \mathrm{cycleLen}(\sigma, i)$. We prove that $\mathrm{cycleOf}\,\sigma\,i$ is duplicate-free (\texttt{cycleOf\_nodup}), contains $i$ (\texttt{mem\_cycleOf\_self}), satisfies $j \in \mathrm{cycleOf}\,\sigma\,i \iff \exists t,\; \sigma^t(i) = j$ (\texttt{mem\_cycleOf\_iff}), and induces an equivalence relation \texttt{SameCycle} whose classes have identical cycle lengths (\texttt{cycleLen\_eq\_of\_sameCycle}).

Selecting the unique minimum-index element of each orbit via \texttt{isCycleRep} produces a canonical duplicate-free list of cycle representatives $\mathrm{cycleReps}\,\sigma$, defining:
\begin{align*}
\mathrm{cycles}(\sigma) &= (\mathrm{cycleReps}\,\sigma).\mathrm{map}\,(\mathrm{cycleOf}\,\sigma), \\
\mathrm{numCycles}(\sigma) &= (\mathrm{cycleReps}\,\sigma).\mathrm{length}, \\
\mathrm{cycleType}(\sigma) &= (\mathrm{cycleReps}\,\sigma).\mathrm{map}\,(\mathrm{cycleLen}\,\sigma).
\end{align*}

\begin{theorem}[Cycle Decomposition Partition]
For every permutation $\sigma \in S_n$:
\begin{enumerate}
\item Every $i \in \mathrm{Fin}\,n$ belongs to $\mathrm{cycleOf}\,\sigma\,r$ for a unique $r \in \mathrm{cycleReps}\,\sigma$ (\texttt{exists\_unique\_cycleRep}), and distinct representatives yield disjoint cycles (\texttt{cycleOf\_disjoint}).
\item The flattened cycle list permutes $\mathrm{List.finRange}\,n$ (\texttt{cycles\_flatten\_perm}).
\item Every entry of $\mathrm{cycleType}(\sigma)$ is strictly positive (\texttt{cycleType\_pos}) and $\sum \mathrm{cycleType}(\sigma) = n$ (\texttt{sum\_cycleType}).
\item $\mathrm{numCycles}(\mathrm{id}) = n$ (\texttt{numCycles\_id}), and every involution $\sigma^2 = \mathrm{id}$ has all cycle lengths in $\{1, 2\}$ (\texttt{cycleLen\_involution\_fix}, \texttt{cycleLen\_involution\_move}).
\end{enumerate}
\end{theorem}

\section{Finite Group Actions, Orbit-Stabilizer, and Burnside's Lemma}
\label{sec:burnside}

A finite group (\texttt{FinGroup} $\alpha$) wraps a duplicate-free carrier list \texttt{elems} with decidable equality, group operations \texttt{one}, \texttt{mul}, \texttt{inv}, closure proofs, and group axioms. A left action (\texttt{FinAction G X}) wraps a duplicate-free domain list \texttt{dom} with decidable equality and a closed action $\mathrm{act} : \alpha \to X \to X$ satisfying \texttt{act\_one} and \texttt{act\_mul}.

For $x \in X$ and $g \in G$, we define the stabilizer $\mathrm{stab}(x)$, orbit $\mathrm{orbit}(x) = \mathrm{dedupList}(G \cdot x)$, fixed-point set $\mathrm{fixSet}(g)$, and a canonical duplicate-free list of orbit representatives $\mathrm{orbitReps}(A)$ constructed by right-folding over \texttt{dom}. We prove that \texttt{orbitReps} hits every orbit exactly once (\texttt{orbitReps\_nodup}, \texttt{exists\_orbitRep}, \texttt{orbitReps\_disjoint}) and that concatenating the orbits of \texttt{orbitReps} permutes \texttt{dom} (\texttt{dom\_perm\_flatMap\_orbits}).

\begin{theorem}[Orbit-Stabilizer Theorem, \texttt{FinAction.orbit\_stabilizer}]
For every $x \in X$, $|\mathrm{orbit}(x)| \cdot |\mathrm{stab}(x)| = |G|$.
\end{theorem}
\begin{proof}
Partition $G$ by the map $g \mapsto g \cdot x$ over $\mathrm{orbit}(x)$ using \texttt{sumBy\_partition}. For each $y = g_0 \cdot x \in \mathrm{orbit}(x)$, left multiplication by $g_0$ gives a bijection between $\mathrm{stab}(x)$ and the fiber $\{g \in G \mid g \cdot x = y\}$ (\texttt{fiber\_card\_eq\_stab}). Summing $|\mathrm{stab}(x)|$ over $|\mathrm{orbit}(x)|$ terms yields the identity.
\end{proof}

Conjugation (\texttt{stab\_card\_eq\_of\_mem\_orbit}) shows that $|\mathrm{stab}(y)| = |\mathrm{stab}(x)|$ whenever $y \in \mathrm{orbit}(x)$.

\begin{theorem}[Weighted Burnside's Lemma, \texttt{FinAction.weighted\_burnside}]
Let $R$ be a \texttt{CommSemiring} and let $w : X \to R$ be orbit-invariant: $w(g \cdot x) = w(x)$ for all $g \in G$ and $x \in \mathrm{dom}$. Then
\[
\left(\sum_{r \in \mathrm{orbitReps}(A)} w(r)\right) \cdot \mathrm{ofNat}(|G|)
=
\sum_{g \in G} \sum_{x \in \mathrm{fixSet}(g)} w(x).
\]
In particular, setting $w \equiv 1$ over $\mathbb{N}$ yields Burnside's lemma (\texttt{FinAction.burnside}):
\[
|\mathrm{orbitReps}(A)| \cdot |G| = \sum_{g \in G} |\mathrm{fixSet}(g)|.
\]
\end{theorem}
\begin{proof}
Double-counting pairs $(g, x) \in G \times \mathrm{dom}$ with $g \cdot x = x$ weighted by $w(x)$ via \texttt{sumBy\_if} and \texttt{sumBy\_swap} rewrites the right-hand side as $\sum_{x \in \mathrm{dom}} \mathrm{ofNat}(|\mathrm{stab}(x)|) \cdot w(x)$. Reordering \texttt{dom} by \texttt{dom\_perm\_flatMap\_orbits}, each orbit $O = \mathrm{orbit}(r)$ contributes $|\mathrm{orbit}(r)| \cdot |\mathrm{stab}(r)| \cdot w(r) = |G| \cdot w(r)$ by orbit-stabilizer, stabilizer constancy, and orbit invariance of~$w$.
\end{proof}

\section{Cycle Index Polynomials and the Polya Enumeration Theorem}
\label{sec:polya}

We enumerate all colorings $\mathrm{Fin}\,n \to \mathrm{Fin}\,k$ recursively as a duplicate-free list \texttt{allColorings n k} of length $k^n$ (\texttt{allColorings\_length}, \texttt{mem\_allColorings}, \texttt{allColorings\_nodup}). Any group homomorphism $\mathrm{act} : \alpha \to \mathrm{Perm}\,n$ induces a left action on colorings (\texttt{coloringAction}) via $(g \cdot c)(i) = c((\mathrm{act}\,g)^{-1}(i))$.

Given color weights $w : \mathrm{Fin}\,k \to R$ in a \texttt{CommSemiring R}, define the coloring weight and degree-$j$ power sum by
\[
\mathrm{coloringWeight}\,w\,c = \prod_{i \in \mathrm{Fin}\,n} w(c(i)),
\qquad
\mathrm{powerSum}\,w\,j = \sum_{a \in \mathrm{Fin}\,k} w(a)^j.
\]
Because $\sigma^{-1}$ permutes $\mathrm{Fin}\,n$, \texttt{coloringWeight\_perm} establishes orbit invariance of $\mathrm{coloringWeight}\,w$.

\begin{lemma}[Cycle Fixed-Point Characterization and Bijection]
A coloring $c : \mathrm{Fin}\,n \to \mathrm{Fin}\,k$ is fixed by $\sigma \in S_n$ if and only if $c$ is constant on every cycle of~$\sigma$ (\texttt{fixed\_coloring\_iff\_const\_on\_cycles}). The computable map \texttt{expandCycleColoring} gives a bijection from $\mathrm{allColorings}\,(\mathrm{numCycles}\,\sigma)\,k$ onto $\mathrm{Fix}(\sigma)$ (\texttt{perm\_fixColorings\_cycleColorings}).
\end{lemma}

Combining this bijection with the inductive product-of-sums identity (\texttt{sum\_allColorings\_prod}) and the flattened cycle partition (\texttt{cycles\_flatten\_perm}) gives both the unweighted and weighted fixed-point theorems:

\begin{theorem}[Fixed-Point Counting and Weight Factorization]
For every $\sigma \in S_n$, $k \in \mathbb{N}$, and weight function $w : \mathrm{Fin}\,k \to R$:
\begin{enumerate}
\item (\texttt{fixCount\_eq\_pow\_numCycles}) $|\mathrm{Fix}(\sigma)| = k^{\mathrm{numCycles}(\sigma)}$.
\item (\texttt{sum\_fix\_coloringWeight}) $\displaystyle\sum_{c \in \mathrm{Fix}(\sigma)} \mathrm{coloringWeight}\,w\,c = \prod_{\ell \in \mathrm{cycleType}(\sigma)} \mathrm{powerSum}\,w\,\ell$.
\end{enumerate}
\end{theorem}

\begin{definition}[Cycle Index Polynomial]
For a finite group $G$ acting via $\mathrm{act} : \alpha \to \mathrm{Perm}\,n$, the \emph{scaled cycle index} over any \texttt{CommSemiring R} and the \emph{exact rational cycle index polynomial} over $\mathbb{Q}$ are
\[
\mathrm{scaledCycleIndex}\,G\,\mathrm{act}\,x = \sum_{g \in G} \prod_{\ell \in \mathrm{cycleType}(\mathrm{act}\,g)} x(\ell),
\qquad
Z_G(x) = \frac{\mathrm{scaledCycleIndex}\,G\,\mathrm{act}\,x}{|G|}.
\]
\end{definition}

We verify the normalization $Z_G(1, 1, \dots, 1) = 1$ (\texttt{cycleIndex\_one}) and the constant specialization $Z_G(k, k, \dots, k) = \frac{1}{|G|}\sum_{g \in G} k^{\mathrm{numCycles}(\mathrm{act}\,g)}$ (\texttt{cycleIndex\_const}).

\begin{theorem}[Burnside's Lemma for Colorings]
For every action of $G$ on $\mathrm{Fin}\,n$ and palette size $k$:
\begin{align*}
|\mathrm{Orbits}| \cdot |G| &= \sum_{g \in G} k^{\mathrm{numCycles}(\mathrm{act}\,g)} && (\text{\normalfont\texttt{burnside\_colorings}}), \\
|\mathrm{Orbits}| &= Z_G(k, k, \dots, k) \quad \text{in }\mathbb{Q} && (\text{\normalfont\texttt{burnside\_colorings\_rat}}).
\end{align*}
\end{theorem}

\begin{theorem}[Polya Enumeration Theorem]
For every action of $G$ on $\mathrm{Fin}\,n$, palette size $k$, \texttt{CommSemiring R}, and color weights $w : \mathrm{Fin}\,k \to R$, writing $O = \mathrm{orbitReps}(A)$:
\begin{align*}
\left(\sum_{r \in O} \mathrm{coloringWeight}\,w\,r\right) \cdot \mathrm{ofNat}(|G|)
&= \sum_{g \in G} \prod_{\ell \in \mathrm{cycleType}(\mathrm{act}\,g)} \mathrm{powerSum}\,w\,\ell, \\
\sum_{r \in O} \mathrm{coloringWeight}\,w\,r
&= Z_G\bigl(\mathrm{powerSum}\,w\bigr) \quad \text{in }\mathbb{Q},
\end{align*}
proved as \texttt{polya\_enumeration} and \texttt{polya\_enumeration\_rat}, respectively.
\end{theorem}

\section{Cyclic Groups $C_n$ (Necklaces) and Dihedral Groups $D_n$ (Bracelets)}
\label{sec:families}

We define Euler's totient function $\varphi(d) = |\{0 \le r < d \mid \gcd(d, r) = 1\}|$ (\texttt{totient}, with $\varphi(1) = 1$) and positive divisors $\mathrm{divisors}(n)$. Using the number-theoretic equivalence $n \mid t r \iff (n / \gcd(n, r)) \mid t$ (\texttt{dvd\_mul\_iff\_div\_gcd\_dvd}) and the bijection $s \mapsto d s$ between $\{s < n/d \mid \gcd(n/d, s)=1\}$ and $\{r < n \mid \gcd(n, r)=d\}$ (\texttt{count\_gcd\_eq\_totient}), followed by the divisor involution $d \mapsto n/d$, we prove the totient grouping theorem (\texttt{sum\_gcd\_eq\_sum\_totient}): for any $n > 0$ and $f : \mathbb{N} \to R$,
\[
\sum_{r=0}^{n-1} f(\gcd(n, r)) = \sum_{d \mid n} \mathrm{ofNat}(\varphi(d)) \cdot f(n / d).
\]

\subsection{Cyclic Groups $C_n$ and Necklaces}
The cyclic group \texttt{cyclicGroup n hn} acts on $\mathrm{Fin}\,n$ by rotation $\mathrm{rotPerm}\,r : i \mapsto (i + r) \bmod n$. We prove that every cycle of $\mathrm{rotPerm}\,r$ has length $n / \gcd(n, r)$ (\texttt{cycleLen\_rotPerm}), so
\[
\mathrm{cycleType}(\mathrm{rotPerm}\,r) = \mathrm{List.replicate}\bigl(\gcd(n, r),\, n / \gcd(n, r)\bigr)
\quad (\text{\normalfont\texttt{cycleType\_rotPerm}}),
\]
and hence $\mathrm{numCycles}(\mathrm{rotPerm}\,r) = \gcd(n, r)$ (\texttt{numCycles\_rotPerm}). Applying \texttt{sum\_gcd\_eq\_sum\_totient} gives:
\begin{theorem}[Necklace Cycle Index, Count, and Inventory]
For any $n > 0$, $k \in \mathbb{N}$, and weight function $w : \mathrm{Fin}\,k \to R$:
\begin{align*}
\mathrm{scaledCycleIndex}\,C_n\,x
&= \sum_{d \mid n} \mathrm{ofNat}(\varphi(d)) \cdot x(d)^{n/d}, \\
\mathrm{numNecklaces}\,n\,k \cdot n
&= \sum_{d \mid n} \varphi(d) \cdot k^{n/d}, \\
\left(\sum_{O \in \mathrm{Necklaces}} w(O)\right) \cdot \mathrm{ofNat}(n)
&= \sum_{d \mid n} \mathrm{ofNat}(\varphi(d)) \cdot (\mathrm{powerSum}\,w\,d)^{n/d},
\end{align*}
proved as \texttt{scaledCycleIndex\_cyclic}, \texttt{necklace\_count\_formula}, and \texttt{polya\_necklaces}.
\end{theorem}

\subsection{Dihedral Groups $D_n$ and Bracelets}
We represent the dihedral group $D_n$ of order $2n$ (\texttt{dihedralGroup n hn}) on $\mathrm{Fin}\,n \times \mathrm{Bool}$, where $(r, \mathrm{false})$ denotes the rotation $i \mapsto (r + i) \bmod n$ and $(r, \mathrm{true})$ denotes the reflection $i \mapsto (r - i) \bmod n$ (\texttt{reflPerm r}). We prove that each reflection is an involution (\texttt{reflPerm\_sq}) and establish the general involution monomial formula (\texttt{involution\_cycleMonomial}): if $\sigma^2 = \mathrm{id}$ has $\mathrm{numFix}$ fixed points, then
\[
\prod_{\ell \in \mathrm{cycleType}(\sigma)} x(\ell) = x(1)^{\mathrm{numFix}} \cdot x(2)^{(n - \mathrm{numFix})/2}.
\]

A point $i$ is fixed by $\mathrm{reflPerm}\,r$ iff $2i \equiv r \pmod{n}$ (\texttt{reflPerm\_fix\_iff}). Counting solutions gives:
\begin{itemize}
\item Odd $n$: every reflection has exactly $1$ fixed point (\texttt{reflPerm\_numFix\_odd}).
\item Even $n$, even $r$ ($n/2$ reflections): exactly $2$ fixed points (\texttt{reflPerm\_numFix\_even\_even}).
\item Even $n$, odd $r$ ($n/2$ reflections): $0$ fixed points (\texttt{reflPerm\_numFix\_even\_odd}).
\end{itemize}
Combining the rotation and reflection sums yields the exact bracelet formulas:

\begin{theorem}[Bracelet Cycle Indices and Counting]
For odd $n > 0$ (\texttt{scaledCycleIndex\_dihedral\_odd}, \texttt{bracelet\_count\_odd}):
\begin{align*}
\mathrm{scaledCycleIndex}\,D_n\,x &= \sum_{d \mid n} \mathrm{ofNat}(\varphi(d)) \cdot x(d)^{n/d} + \mathrm{ofNat}(n) \cdot x(1)\, x(2)^{(n-1)/2}, \\
\mathrm{numBracelets}\,n\,k \cdot 2n &= \sum_{d \mid n} \varphi(d) \cdot k^{n/d} + n\, k^{(n+1)/2}.
\end{align*}
For even $n > 0$ (\texttt{scaledCycleIndex\_dihedral\_even}, \texttt{bracelet\_count\_even}):
\begin{align*}
\mathrm{scaledCycleIndex}\,D_n\,x &= \sum_{d \mid n} \mathrm{ofNat}(\varphi(d)) \cdot x(d)^{n/d} + \mathrm{ofNat}(n/2)\bigl(x(1)^2 x(2)^{n/2 - 1} + x(2)^{n/2}\bigr), \\
\mathrm{numBracelets}\,n\,k \cdot 2n &= \sum_{d \mid n} \varphi(d) \cdot k^{n/d} + (n/2)\, k^{n/2 + 1} + (n/2)\, k^{n/2}.
\end{align*}
\end{theorem}

\section{Concrete Verified Instances}
\label{sec:instances}

Specializing the general cyclic and dihedral theorems yields exact rational cycle indices and orbit counts for $C_4, C_5, C_6, D_4, D_5$, and $D_6$ with $k = 2$ and $k = 3$ colors, summarized in Table~\ref{tab:instances}. All counts are derived directly from \texttt{necklace\_count\_formula}, \texttt{bracelet\_count\_odd}, and \texttt{bracelet\_count\_even} without brute-force enumeration of $k^n$ colorings.

\begin{table}[h]
\centering
\caption{Machine-checked cycle index polynomials and orbit counts for necklaces ($C_n$) and bracelets ($D_n$) in \texttt{PolyaEnumeration.lean}.}
\label{tab:instances}
\small
\begin{tabular}{@{}llrr@{}}
\toprule
Group & Cycle index polynomial $Z_G(x_1,\dots,x_n)$ & $k = 2$ & $k = 3$ \\
\midrule
$C_4$ & $\frac{1}{4}(x_1^4 + x_2^2 + 2x_4)$ & $6$ & $24$ \\
$C_5$ & $\frac{1}{5}(x_1^5 + 4x_5)$ & $8$ & $51$ \\
$C_6$ & $\frac{1}{6}(x_1^6 + x_2^3 + 2x_3^2 + 2x_6)$ & $14$ & $130$ \\
$D_4$ & $\frac{1}{8}(x_1^4 + 2x_1^2 x_2 + 3x_2^2 + 2x_4)$ & $6$ & $21$ \\
$D_5$ & $\frac{1}{10}(x_1^5 + 5x_1 x_2^2 + 4x_5)$ & $8$ & $39$ \\
$D_6$ & $\frac{1}{12}(x_1^6 + 3x_1^2 x_2^2 + 4x_2^3 + 2x_3^2 + 2x_6)$ & $13$ & $92$ \\
\bottomrule
\end{tabular}
\end{table}

We also instantiate the weighted Polya Enumeration Theorem using \texttt{twoColorWeight a b}:
\begin{itemize}
\item Symbolic $2$-color inventories for all $a, b \in \mathbb{Q}$: \texttt{polya\_C4\_symbolic}, \texttt{polya\_D4\_symbolic}, and \texttt{polya\_D6\_symbolic}.
\item Concrete weighted evaluations at $(a, b) = (1, 2)$:
\begin{itemize}
\item \texttt{polya\_D4\_weight\_1\_2}: $D_4$ weighted sum equals $35$ ($1 + 2 + 2 \cdot 4 + 8 + 16 = 35$).
\item \texttt{polya\_C6\_weight\_1\_2}: $C_6$ weighted sum equals $191$ ($1 + 2 + 3 \cdot 4 + 4 \cdot 8 + 3 \cdot 16 + 32 + 64 = 191$).
\item \texttt{polya\_D6\_weight\_1\_2}: $D_6$ weighted sum equals $183$ ($191 - 8$, reflecting the single chiral pair of weight $1^3 \cdot 2^3 = 8$ that merges under reflection).
\end{itemize}
\end{itemize}

\section{Verification and Axiom Audit}
\label{sec:audit}

The file \texttt{PolyaEnumeration.lean} (3{,}024 lines, 136{,}300 bytes) compiles under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) with zero imports, exit code~0, zero errors, and zero warnings. It contains zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, or \texttt{import}. Table~\ref{tab:axioms} summarizes the \texttt{\#print axioms} audit of 30 key declarations captured verbatim in \texttt{anc/verification.log} (timestamp \texttt{2026-12-27T03:14:05Z}).

\begin{table}[h]
\centering
\caption{Summary of \texttt{\#print axioms} for the 30 audited declarations in \texttt{anc/verification.log}.}
\label{tab:axioms}
\small
\begin{tabular}{@{}lrp{7.4cm}@{}}
\toprule
Axiom set & Count & Declarations (\texttt{PolyaEnumeration.*}) \\
\midrule
\texttt{propext} & 2 & \texttt{sumBy\_partition}, \texttt{allColorings\_length} \\
\addlinespace
\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} & 28 &
\texttt{pigeonhole\_fin}, \texttt{Perm.cycles\_flatten\_perm}, \texttt{Perm.sum\_cycleType}, \texttt{Perm.cycleType\_pos}, \texttt{FinAction.orbit\_stabilizer}, \texttt{FinAction.weighted\_burnside}, \texttt{FinAction.burnside}, \texttt{coloringWeight\_perm}, \texttt{sum\_allColorings\_prod}, \texttt{fixed\_coloring\_iff\_const\_on\_cycles}, \texttt{fixCount\_eq\_pow\_numCycles}, \texttt{sum\_fix\_coloringWeight}, \texttt{cycleIndex\_one}, \texttt{cycleIndex\_const}, \texttt{burnside\_colorings}, \texttt{burnside\_colorings\_rat}, \texttt{polya\_enumeration}, \texttt{polya\_enumeration\_rat}, \texttt{sum\_gcd\_eq\_sum\_totient}, \texttt{cycleType\_rotPerm}, \texttt{scaledCycleIndex\_cyclic}, \texttt{necklace\_count\_formula}, \texttt{polya\_necklaces}, \texttt{scaledCycleIndex\_dihedral\_odd}, \texttt{scaledCycleIndex\_dihedral\_even}, \texttt{bracelet\_count\_odd}, \texttt{bracelet\_count\_even}, \texttt{polya\_D6\_symbolic} \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI Disclosure}
This formalization (\texttt{PolyaEnumeration.lean}) and accompanying manuscript (\texttt{main.tex}) were authored using Google Gemini (Antigravity) and machine-checked with the Lean~4.37.1 proof assistant (Lean FRO). No human author claims authorship of the mathematical proofs or exposition; the human contributor (Jaden Wong) sponsored and submitted the verified artifact. All mathematical claims are backed directly by the Lean~4.37.1 kernel verification transcript in \texttt{anc/verification.log}.

\end{document}